\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1in,bottom=.91in]{geometry}
\usepackage{graphicx,needspace}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=8pt]{caption}
\usepackage[colorlinks=true,linkcolor=teal!45!black,citecolor=teal!45!black,urlcolor=teal!45!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Small-time recovery of an oscillator qubit under phase diffusion and jumps},pdfauthor={Mark Gladden - Astra 6.2},
pdfsubject={Quantum information and quantum error correction (quant-ph); Functional analysis (math.FA); probability (math.PR)},
pdfkeywords={bosonic codes; phase diffusion; entanglement fidelity; logarithmic asymptotics; L\'evy processes; Knill--Laflamme conditions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Dom}{Dom}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\epsilon}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Small-time recovery of an oscillator qubit\\under phase diffusion and jumps}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vspace{.65em}
  {\large\@author\par}
  \end{center}\vspace{.25em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
How accurately can one fixed, normalizable oscillator qubit be recovered after a small random number rotation? For Gaussian phase variance \(t\), let \(Q\) be minus the logarithm of the optimal Bell infidelity and \(L=\log(1/t)\). Every fixed code has \(t^{1/3}Q\to0\). At the finer scale \(R=t^{-1/3}L^{-2/3}\), we prove only \(\liminf Q/R=0\). No code attains a uniform lower bound of order \(t^{-1/3}L^{-\beta}\) for \(\beta\le2/3\), whereas for each \(\beta>2/3\) and each \(E>1\) there is a fixed code attaining this order with all number moments finite and common mean below \(E\). At the critical first logarithm the power of \(\log L\) has the same threshold. The converse extends to fixed finite blocks with positive-definite Gaussian phase covariance. For a single oscillator with circle-valued L\'evy phase noise, a code with error smaller than every power of \(t\) exists exactly when the jump support generates a finite closed subgroup. Otherwise each fixed code has a polynomial error floor. For diffusion with one irrational Poisson kick angle, each positive integer error order is attained by a fixed code and decoder. Independent Gaussian jitter preserves that order for sufficiently rapidly shrinking widths and gives logarithmic error exponent one for sufficiently slowly shrinking widths. No sharp crossover constant is claimed. Recovery is deterministic and uses no noise record.
\end{abstract}

\section{A fixed memory, two noise laws}

Consider a storage interval in which the only disturbance of a harmonic oscillator is a rotation \(U_x=e^{-ixN}\), where \(N\ket n=n\ket n\), \(n=0,1,\ldots\). For an illustrative two-outcome noise model, the oscillator is either left alone or rotated by a known angle \(\theta\), each with probability one half. The missing information is whether the kick occurred. A code can correct this channel exactly if and only if \(V^*U_\theta V\) is scalar, where \(V:\mathbb C^2\to\ell^2(\N_0)\) encodes the qubit. In contrast, every coefficient in a formal expansion of this compression about zero is scalar as soon as
\begin{equation}\label{eq:mom}
 V^*N^k V=m_k I_2,\qquad k=0,1,\ldots,
\end{equation}
on a code in the domain of all number powers. Those infinitely many identities need not imply correctability at a single nonzero angle. For example, the difference of the two diagonal entries of the compression can be proportional to
\[
 \exp[-(1-e^{-i\theta})^{-1/2}].
\]
This function is nonzero off \(2\pi\mathbb Z\), but every derivative at zero vanishes. Below we construct the underlying normalizable code and estimate a \emph{channel error}, rather than identifying a Taylor series with a physical rotation.

For a channel \(M\) on the oscillator let
\[
 \e_C(M)=\inf_{\mathcal R}\big\{1-
 \bra{\Omega}(\id\otimes\mathcal R M\mathcal V)(\ket\Omega\bra\Omega)
 \ket{\Omega}\big\},
 \quad \ket{\Omega}=(\ket{00}+\ket{11})/\sqrt2 ,
\]
where \(\mathcal V(\rho)=V\rho V^*\) and \(\mathcal R\) ranges over deterministic completely positive trace-preserving (CPTP) decoders to the qubit. We fix \(V\) before taking \(t\downarrow0\). A decoder may use the noise law and time, but has no noise record or noiseless memory shared with the encoding. We call an error \emph{flat} if it is \(O(t^M)\) for every \(M>0\). The Bell criterion is operational on this finite logical input. Indeed for any decoded channel with infidelity \(e\), its normalized Choi state has trace distance from \(\ket\Omega\bra\Omega\) at most \(\sqrt e\) and at least \(e\) by the Bell projection test. The diamond distance on logical inputs is bounded above by the input dimension times the Choi trace norm: a pure input with reference is \((A\otimes I)\ket\Omega\), with \(\|A\|^2\le2\), up to a reference isometry. Thus flatness in this metric is equivalent to flatness of the recoverable logical diamond error. Our quantitative logarithmic constants and integer powers below concern \(\e_C\), not an unconstrained diamond distance on the physical oscillator.

For Brownian rotation of variance \(t\), the channel \(\Phi_t\) multiplies \(\ket n\bra m\) by \(e^{-t(n-m)^2/2}\). Write \(Q_C(t)=\log(1/\e_C(\Phi_t))\) and \(L_t=\log(1/t)\), using natural logarithms unless the base is indicated. Our first result identifies a boundary for \(Q_C\).

\begin{theorem}[Gaussian boundary]\label{t:gauss}
Every fixed normalizable qubit code has positive error for \(t>0\) and \(t^{1/3}Q_C(t)\to0\). Put
\[
 R_\beta(t)=t^{-1/3}L_t^{-\beta},\qquad
 S_\gamma(t)=t^{-1/3}L_t^{-2/3}(\log L_t)^{-\gamma}.
\]
For \(\beta\le 2/3\) there are no \(c>0,A<\infty\) with \(Q_C(t)\ge cR_\beta(t)-A\) at all sufficiently small times. The analogous exclusion holds for \(S_\gamma\) when \(\gamma\le 2/3\). For each \(\beta>2/3\) a fixed code satisfies \(Q_C=\Theta(R_\beta)\). For each \(\gamma>2/3\) a fixed code satisfies \(Q_C=\Theta(S_\gamma)\). These codes obey \eqref{eq:mom}. For the \(R_\beta\) family the common mean can be chosen below any given \(E>1\).
\end{theorem}

At each critical scale, \(R_{2/3}\) or \(S_{2/3}\), the conclusion is a zero \emph{liminf} for the ratio of \(Q_C\) to that scale, not a zero limit. No uniform onset over encodings or exclusion of exceptional times at that scale is implicit. The theorem holds also for any fixed finite block with nonsingular Gaussian phase covariance as shown in Section~\ref{s:block}.

For a general circle-valued L\'evy phase law let \(\nu\) be its jump measure away from the identity and \(H_\nu=\overline{\langle\supp\nu\rangle}\). The Brownian part of the law need not vanish.
\begin{theorem}[Jump criterion]\label{t:jumps}
A fixed single-mode qubit code with flat optimal error exists if and only if \(H_\nu\) is finite. Otherwise, for each fixed normalizable qubit code there exist an integer \(d\ge1\), \(c>0\) and \(t_0>0\) with \(\e_C(t)\ge ct^d\) for \(0<t<t_0\). No moment or finite-activity condition is imposed on the necessary side.
\end{theorem}
One cannot choose a common \(d\) in general. For one fixed irrational Poisson kick angle, in the presence of independent diffusion, Section~\ref{s:kicks} constructs a code with error \(\Theta(t^m)\) for each fixed \(m\ge1\). Section~\ref{s:jitter} shows how accurately that angle must be specified to retain the order.

\paragraph{Relation to earlier results.}
Finite Fock superpositions in binomial bosonic codes correct bounded-degree polynomial errors by matching finitely many moments \cite[Sec.~II]{michael}. Ouyang and Campbell use signed coefficients for number-shift correction and a finite Taylor expansion for Gaussian rotations \cite[Sec.~III and Lemma~6]{ouyang}. Their Theorem~2 includes gap \(g=1\); its lower bound for worst-input trace distance becomes vacuous as noise vanishes at fixed gap. Here Bell infidelity obeys a fixed-code asymptotic converse without a moment hypothesis, and the matching encoding is fixed and generally has infinite support. The estimate for ideal number--phase lattice states in \cite[Eq.~(21)]{hu} concerns a different order of normalization and limits.

The optimized Bell overlap in Lemma~\ref{l:polar} is the equal-prior case of the binary classical--quantum max-entropy identity \cite[arXiv Eq.~(19)]{ckw}, using min/max duality and the singlet-fraction formula for a separable physical Hilbert space \cite[Eq.~(3), Prop.~6]{far}. Our polar-decomposition proof exhibits an optimal decoder. Moment indeterminacy and the distinction between moments and a characteristic function have classical and quantum precedents \cite{stoyanov,loughlin}. Ostrovska and Turan give signed weights on \(\{2^j:j\ge0\}\) annihilating every number moment \cite[proof of Thm.~2.1, \(a=2\)]{ot}. Splitting their signs gives \eqref{eq:mom}, hence qualitative Gaussian flatness by Section~\ref{s:energy}, but not the logarithmic rates. The scalar square-root cosine transform used for the tail obstruction also appears in \cite[Sec.~2]{sodin}.

Our use of a boundary-log integral is related to semibounded-Hamiltonian decay bounds \cite{facchi}. Holomorphic functions with prescribed boundary flatness are classical \cite{thilliez,optimalflat}. In particular, the use of a harmonic extension and its conjugate to construct flat functions is not new \cite[Prop.~3.9]{optimalflat}. In the weighted Wiener algebra \(A^+_1\), Agrafeuil's ideal theorem \cite[Thm.~3.4]{agrafeuil} puts \((1-z)^2\) in the closure of polynomial multiples of a smooth outer function flat at \(1\) and nonzero elsewhere on the closed disk. Applied to a smooth outer representative of a first-log profile, this gives an alternative existence argument for the near-one mean via sign splitting. The ideal theorem itself does not estimate recovery error. Trace-ideal kernel estimates are also established \cite{delgado}. The step that connects them here is a two-sided estimate for an actual recoverable qubit error. The lower estimate needs only one nonconstant environmental observable. The upper estimate needs control in trace norm.

Knill--Laflamme (KL) correction \cite{kl}, its infinite-dimensional formulation \cite{bkk}, graded errors \cite{klv}, perturbative reversibility \cite{beny}, and information--disturbance duality \cite{bo} underlie the jump results. Finite cyclic sectors already occur in rotation-symmetric codes \cite{grimsmo}. Twirling L\'evy processes give standard channel semigroups \cite{aniello}. The jump criterion combines finite words in the support with a lower bound uniform over all decoders. A repeated polynomial root at \(1\) and sign splitting also appear in Ouyang's permutation-invariant qudit codes \cite[Thm.~5.1]{ouyangpi}. These finite-degree constructions and Taylor bounds are ingredients for prescribed-order correction; they do not state the joint, all-degree result here. The quantitative construction corrects \emph{mixed} products of number polynomials and finitely many rotations with one recovery. Neither a theory of general noise distance nor a new flat-function method is needed.

\section{What the environment distinguishes}\label{s:env}
For a phase law \(\eta\) on the circle or its real cover, denote its channel by \(\Phi_\eta\). The phase register is the environment in the isometric dilation \((W\psi)(x)=U_x\psi\) with measure \(\eta(dx)\). Tracing the oscillator out of \(\ket{Wu}\bra{Wu}\) gives the environmental state, which has kernel \(\bra u U_{x-y}\ket u\) in one of the two conjugate kernel conventions. For a pair of orthogonal logical vectors, identified here with their encodings, write
\[
 G(s)=\bra u U_s\ket u-\bra v U_s\ket v
     =\sum_{n\ge0} g_ne^{-ins},\qquad
 g_n=|\langle n|u\rangle|^2-|\langle n|v\rangle|^2 .
\]
Some such pair has \(G\not\equiv0\): the compressions \(V^*\ket n\bra n V\) sum to the identity but have rank at most one. Diagonalize any nonzero one. This gives a nonzero coefficient, \(\sum|g_n|\le2\) and \(G(0)=0\).

\begin{lemma}\label{l:witness}
For any pair as above and any \(\eta\),
\[
 16\e_C(\Phi_\eta)\ \ge\ \|\sigma_u-\sigma_v\|_1^2\
 \ge\ I_G(\eta):=\iint|G(x-y)|^2\,\eta(dx)\eta(dy),
\]
where \(\sigma_j\) are the conditional environmental states. For the Gaussian law of variance \(t\),
\begin{equation}\label{eq:heat}
 I_G(t)=\frac1{\sqrt{4\pi t}}\int_{\mathbb R}
        e^{-s^2/(4t)}|G(s)|^2\,ds .
\end{equation}
\end{lemma}
\begin{proof}
Purify the evolution and recovery on a Bell state. If the infidelity is \(e\), projection onto the Bell state (or Uhlmann's theorem) gives a product of this state with an auxiliary pure state at trace distance \(\sqrt e\). Discard the decoded system and all auxiliary registers except the original noise environment. Measure the reference in the conjugate basis \(\bar u,\bar v\). The trace norm of the resulting difference is at most \(2\sqrt e\), so
\((\|\sigma_u-\tau\|_1+\|\sigma_v-\tau\|_1)/2\le2\sqrt e\)
for a single state \(\tau\). The triangle inequality proves the first claim, uniformly over recoveries. The integral is the squared Hilbert--Schmidt norm of the difference kernel, at most the squared trace norm. For two independent Gaussians the difference has variance \(2t\).
\end{proof}

For an upper bound on recovery error we now use extra structure. Suppose the two basis states have disjoint number supports and hence lie in orthogonal spaces \(\mathcal H_0,\mathcal H_1\) invariant under every \(U_x\). Write \(\Psi_j=W\ket{j_L}\) and \(X=\Tr_E\ket{\Psi_0}\bra{\Psi_1}\).
\begin{lemma}\label{l:polar}
For disjoint number supports and any phase law,
\[
 1-\e_C=\frac{1+\|X\|_1}{2}
 =\frac{1+F_{\rm root}(\sigma_0,\sigma_1)}2,\qquad
 \e_C\le\tfrac14\|\sigma_0-\sigma_1\|_1 ,
\]
where \(F_{\rm root}(\rho,\tau)=\|\sqrt\rho\sqrt\tau\|_1\).
\end{lemma}
\begin{proof}
Expanding the decoded Bell overlap gives two diagonal terms each at most one, and two conjugate cross terms each of modulus at most \(\|X\|_1\), all divided by four. The cross-term bound follows from operator-norm contractivity of the unital adjoint of the decoder. For attainment it suffices to isometrically map \(\mathcal H_j\) to \(\ket j\otimes\mathcal S\) with syndrome isometries \(D_j\), then trace out \(\mathcal S\). The two diagonal terms are one. Every contraction \(T:\mathcal H_0\to\mathcal H_1\) can be realized as \(D_1^*D_0=T\): set \(D_1 y=(y,0)\), \(D_0x=(Tx,(I-T^*T)^{1/2}x)\). Choose the dual polar contraction of \(X\), so the cross term \(\Tr(TX)=\|X\|_1\). Extend the decoder by preparation on the unused subspace. Uhlmann's variational characterization with the physical spaces as purifiers gives \(\|X\|_1=F_{\rm root}(\sigma_0,\sigma_1)\). Finally \(1-F_{\rm root}\le\|\sigma_0-\sigma_1\|_1/2\).
\end{proof}
In particular, for the equal binary law on \(0,\theta\), \(\sigma_j\) is the \(2\times2\) matrix with diagonal entries \(1/2\) and off-diagonal entries \(a_j/2,\bar a_j/2\), with \(a_j=\bra{j_L}U_\theta\ket{j_L}\). Its trace distance to the other conditional state is \(|a_0-a_1|/2\). The two-state determinant formula gives
\[
 F_{\rm root}^2=\tfrac12\{1+\Re(\bar a_0a_1)
       +\sqrt{(1-|a_0|^2)(1-|a_1|^2)}\}.
\]
The polynomial identities need not give exact recovery for the binary law on \(0,\theta\) at a specified nonzero angle. For Gaussian diffusion they do give flat error under the domain assumption in Section~\ref{s:energy}. For a general phase law a small Hilbert--Schmidt witness alone does not imply a small trace norm.

\section{A logarithmic integral budget}\label{s:budget}
For the nonzero witness in Section~\ref{s:env}, \(g(z)=\sum g_nz^n\) is bounded analytic in the disk and continuous on its closure. Its boundary value is \(G(s)=g(e^{-is})\). In particular
\[
 h(s)=[-\log|G(s)|^2]_+\in L^1(-\pi,\pi).
\]
To see this, divide out the first nonzero power of \(z\); the quotient is bounded, say by \(M\ge1\), and nonzero at zero. Jensen's formula gives a uniform upper bound on the circular means of its nonnegative \(\log M-\log|g(z)/z^k|\) at radii approaching one. Fatou's lemma gives the asserted boundary integral. Thus \(G\) is nonzero almost everywhere and \eqref{eq:heat} proves positivity at all positive times.

For \(0<s<\pi/2\), restrict \eqref{eq:heat} to \([s,2s]\), use its smallest Gaussian weight there, and apply Jensen to \(e^{-h}\). This gives
\begin{equation}\label{eq:jensen}
 16\e_C(\Phi_t)\ge
 \frac{s}{\sqrt{4\pi t}}\exp\left[-\frac{s^2}{t}
                    -\frac1s\int_s^{2s}h(u)\,du\right].
\end{equation}
Taking \(s=\eta t^{1/3}\) with fixed \(\eta>0\) gives \(\limsup t^{1/3}Q_C(t)\le\eta^2\): the scaled integral tends to zero by absolute continuity and the logarithm of the prefactor is negligible. Now let \(\eta\downarrow0\).

The stronger point is that \eqref{eq:jensen} budgets all times simultaneously. Fix \(0<s_0<\pi/2\) and \(t_0>0\). Set
\[
 B(s)=\sup_{0<t<t_0}
 \left[Q_C(t)-\log16-\frac{s^2}{t}+\log\frac{s}{\sqrt{4\pi t}}\right]_+ .
\]
The optimized error is continuous at positive \(t\): the change in Bell overlap is bounded uniformly over recoveries by the variation distance of the Gaussian laws. The supremum may therefore be taken over rational \(t\). Interchanging the two nonnegative integrations gives
\begin{equation}\label{eq:budget}
 \int_0^{s_0} B(s)\,ds
 \le\int_0^{s_0}\frac{ds}{s}\int_s^{2s}h(u)\,du
 \le(\log 2)\int_0^{2s_0}h(u)\,du<\infty.
\end{equation}
Suppose \(Q_C\ge cR_\beta-O(1)\) for all small \(t\). With \(\ell=\log(1/s)\), substitute \(t=A s^3\ell^{3\beta/2}\), so \(\log(1/t)=3\ell+O(\log\ell)\). Then
\[
 Q_C(t)-s^2/t\ \ge\
 \frac{c\,3^{-\beta}A^{-1/3}-A^{-1}+o(1)}{s\ell^{3\beta/2}} .
\]
Take \(A\) large so the numerator stays positive. The other logarithms in \(B\) have order \(O(\ell)\). Its integral diverges if \(3\beta/2\le1\). For \(S_\gamma\), take \(t=A s^3\ell(\log\ell)^{3\gamma/2}\) instead. The lower bound is a positive multiple of \(1/[s\ell(\log\ell)^{3\gamma/2}]\), again nonintegrable for \(\gamma\le2/3\). This proves the two exclusions without assuming that an error curve has a regular asymptotic expansion.

\section{Codes on the allowed side of the boundary}\label{s:construction}
\subsection{From flat boundary values to one decoder}
Let \(f(z)=\sum c_nz^n\) be a nonzero bounded analytic function with real coefficients and a smooth boundary value, flat at \(z=1\) (all tangential derivatives vanish there, including order zero). Integration by parts gives rapid coefficient decay. Termwise differentiation then gives \(\sum n^kc_n=0\) for all \(k\ge0\). With \(c_n^\pm=\max(\pm c_n,0)\), set
\begin{equation}\label{eq:split}
 A_f=\sum c_n^+=\sum c_n^->0,\qquad
 \ket{0_L}=\sum_n\sqrt{c_n^+/A_f}\ket n,\quad
 \ket{1_L}=\sum_n\sqrt{c_n^-/A_f}\ket n .
\end{equation}
The code lies in every \(\Dom N^k\), has disjoint number supports, obeys \eqref{eq:mom}, and has environmental witness \(G(s)=f(e^{-is})/A_f\).

Here is the recovery implicit in the polynomial identities. Give the polynomial errors the semidefinite inner product \((p,q)=\bra{j_L}p(N)^*q(N)\ket{j_L}\), independent of \(j\). Quotient its null space and complete to a Hilbert space \(\mathcal S\). The maps \([p]\mapsto p(N)\ket{j_L}\) extend to isometries with orthogonal ranges. On their sum, identify each vector \(p(N)\ket{j_L}\) with \(\ket j\otimes[p]\), then trace out the syndrome. On the orthogonal complement measure and prepare any logical state. This defines a single CPTP decoder. The unbounded \(p(N)\) act only on the code domain and are not asserted to be physical channel Kraus operators. The same reasoning applies to any linear span of errors acting on the code whose cross Gram matrices are scalar.

For clarity, if \(T\) is an approximating polynomial error and \(\|(U-T)V\|\le\delta\) for a physical unitary \(U\), the decoded Bell output for \(T\) is exactly \(a\ket\Omega\bra\Omega\) with \(a=\|TV\|^2\). Before decoding the difference of the two unnormalized Bell density operators has trace norm at most \((2+\delta)\delta\), by factoring a difference of rank-one operators. Post-decoding this still holds. Measuring the projection orthogonal to the Bell state bounds the infidelity for \(U\) by \((2+\delta)\delta\). For a polynomial of Taylor degree \(M-1\) for \(e^{-ixN}\), the spectral theorem and the real-variable exponential remainder give
\begin{equation}\label{eq:taylor}
 \|(U_x-T)V\|\le |x|^M\|N^MV\|/M!.
\end{equation}
Thus every such code has a fixed decoder flat for Gaussian diffusion, by averaging at each fixed \(M\) over the Gaussian and taking \(M\) as large as needed. It need not be the decoder that attains the logarithmic boundary rate.

\subsection{A family with prescribed first logarithm}\label{s:first}
Let \(a,\lambda>0\), \(B>2\exp(a+1)\). With principal branches define
\[
 w=1-z,\quad \Lambda(w)=\log(B/w),\quad
 H_a(w)=\frac1{w\Lambda(w)^a},\qquad f(z)=\exp[-\lambda H_a(1-z)] .
\]
For \(w=\rho e^{i\theta}\), \(|\theta|<\pi/2\), \(\ell=\log(B/\rho)>a+1\), we have
\(\arg H_a=-\theta+a\arctan(\theta/\ell)\) between \(-\theta\) and zero when \(\theta\ge0\), with the conjugate inequalities otherwise. Hence \(\Re H_a>0\) and \(f\) is bounded by one. On the boundary for \(s>0\),
\(1-e^{-is}=2\sin(s/2)e^{i(\pi/2-s/2)}\).
Consequently, with \(\ell_s=\log[B/(2\sin(s/2))]\),
\begin{equation}\label{eq:boundary}
 \Re H_a(1-e^{-is})\sim\frac{a\pi}{2s\ell_s^{a+1}}
 \qquad(s\downarrow0).
\end{equation}
Indeed \(|H_a|\sim1/(s\ell_s^a)\), while the cosine of its argument is asymptotic to \(a\pi/(2\ell_s)\). By conjugation the same holds with \(|s|\) on the other side. Derivatives of \(H_a(1-e^{-is})\) of each fixed order have at most polynomial growth in \(1/|s|\). Thus \(e^{-\lambda\Re H_a}\) kills all the differentiated factors at zero. These smooth boundary values agree almost everywhere with the radial limits, hence determine the Taylor coefficients by dominated radial convergence. The extension by zero gives a smooth periodic function flat at zero, with real Taylor coefficients. We may use \eqref{eq:split}.

Put \(q=a+1\), \(b=\lambda a\pi\), and
\[
 R=t^{-1/3}L_t^{-2q/3},\quad u_t=t^{1/3}L_t^{-q/3},
 \qquad C_q=\tfrac34(2b3^q)^{2/3}.
\]
We first evaluate the Gaussian \emph{lower} witness. By \eqref{eq:boundary}, its boundary cost \(-\log|G(s)|^2\) is asymptotic to \(b/[|s|\log(B/|s|)^q]\). Writing \(s=y u_t\), the sum of this cost and \(s^2/(4t)\), divided by \(R\), tends uniformly on compact subsets of \(y>0\) to \(y^2/4+b3^q/y\). Its minimum is \(C_q\). For the integral lower bound integrate over a fixed small \(y\)-interval about the minimizer. For the upper bound split at \(y=\delta\) and \(y=D\), with fixed small \(\delta\), large \(D\). On \(0<s<\delta u_t\), the positive model \(1/[s\log(B/s)^q]\) is decreasing in \(s\) there and the uniform relative boundary estimate applies. Thus its scaled cost is at least a fixed multiple of \(1/\delta\). Beyond \(D u_t\) the Gaussian tail alone costs at least \(D^2R/4+o(R)\), since \(G\) is bounded. Polynomial factors in \(t\) do not change these logarithmic estimates. The two halves of the integral are equal. We conclude
\begin{equation}\label{eq:lap}
 -\log I_G(t)\sim C_q R,\qquad
 \limsup_{t\downarrow0} Q_C(t)/R\le C_q .
\end{equation}
The differential of the slow logarithm matters: \(\ell_s^{-a-1}\), rather than \(\ell_s^{-a}\), is the power in \eqref{eq:boundary}. This accounts for the strict threshold in the construction.

For the first-log family \(a=1,\lambda=1,B=e^3\), the asymptotic witness constant in \eqref{eq:lap} is approximately \(11.0495\). Local saddle-centered quadrature gives ratios \(-\log(A_f^2 I_G)/(C_qR)\) approximately \(0.432,\ 0.745,\ 0.950\) at \(t=10^{-6},10^{-24},10^{-192}\), respectively. The normalization is omitted only inside this logarithmic diagnostic. The quadrature uses the exact exponent on a finite window, not an interval enclosure of the full integral. Figure~\ref{fig:firstlog} shows all six times. The times are theoretical, not laboratory noise levels.

\begin{figure}[htbp]
\centering\includegraphics[width=.90\linewidth]{figures/first-log.pdf}
\caption{The first-log witness approaches its asymptotic scale slowly.
The points give the finite-window estimates of
\(-\log(A_f^2 I_G)/(C_qR)\) for \(a=\lambda=1\) and \(B=e^3\).
The horizontal line is the limit for the full witness in \eqref{eq:lap};
it is not a limit for the optimal Bell infidelity. Segments connect the evaluated points.}
\label{fig:firstlog}
\end{figure}

\subsection{Trace-norm estimate for actual recovery}\label{s:trace}
For the Gaussian phase register, change variables \(x_{\rm phase}=\sqrt t\,x\) and absorb the Gaussian densities into Lebesgue measure. The operator \(\Delta_t=\sigma_0-\sigma_1\) is unitarily equivalent (up to conjugating its kernel) to
\[
 K_t(x,y)=(2\pi)^{-1/2}e^{-(x^2+y^2)/4}G(\sqrt t(x-y)).
\]
Use \(D=1-\partial_x^2+x^2\) on \(L^2(\mathbb R)\). Its eigenvalues \(2n+2\), \(n\ge0\), give \(\|D^{-1}\|_2=\pi/\sqrt{24}\). Factoring the kernel operator as \(D^{-1}(DK_t)\) yields
\begin{equation}\label{eq:trace}
 \|\Delta_t\|_1\le(\pi/\sqrt{24})\,\|D_xK_t\|_{L^2(\mathbb R^2)} .
\end{equation}
Here \(G,G',G''\) are smooth and bounded, so differentiation is legitimate on test functions, the differentiated kernel defines a Hilbert--Schmidt operator and the factorization follows by closure. This is an elementary case of the Schatten estimates of Delgado and Ruzhansky \cite{delgado}. Direct differentiation gives the bracket
\[
 (3/2+3x^2/4)G+x\sqrt t\,G'-tG''
\]
times the Gaussian prefactor of \(K_t\). Integrating out \((x+y)/2\) and writing \(s=\sqrt t(x-y)\) bounds \(\|D_xK_t\|_2^2\) (kernel \(L^2\) norm squared) by a constant times
\begin{equation}\label{eq:deriv}
 \frac1{\sqrt t}\int_{\mathbb R}e^{-s^2/(4t)}
 \left[(1+s^4/t^2)|G|^2+t(1+s^2/t)|G'|^2+t^2|G''|^2\right]ds .
\end{equation}
The Gaussian integration uses only moments up to order four. Write \(W(s)=\lambda\Re H_a(1-e^{-is})\). For \(k=0,1,2\), \(|G^{(k)}(s)|\le C|s|^{-M}e^{-W(s)}\) locally by differentiation. Since \(W(s)/\log(1/|s|)\to\infty\), for each \(\eta\in(0,1)\) the right-hand side is bounded by \(C_\eta e^{-(1-\eta)W(s)}\). The part outside a fixed neighborhood of zero in \eqref{eq:deriv} costs \(O(t^{-M'}e^{-c/t})\). On the remaining interval the calculation for \eqref{eq:lap} applies with \(b\) replaced by \((1-\eta)b\), apart from polynomial powers of \(t\). Taking a square root in \eqref{eq:trace} and using Lemma~\ref{l:polar} proves, on letting \(\eta\downarrow0\),
\begin{equation}\label{eq:two}
 \tfrac12 C_q\le \liminf Q_C(t)/R
       \le \limsup Q_C(t)/R\le C_q .
\end{equation}
It is the \emph{trace} estimate that produces the first inequality. The Hilbert--Schmidt computation in \eqref{eq:lap} alone supplies only the last. This proves the \(R_\beta\) assertion with \(\beta=2(a+1)/3\), not an exact optimal leading constant or the existence of a time-independent optimal decoder.

\subsection{A second logarithm}
Choose \(p>1\). Near zero set
\[
 W(s)=\big\{|s|\log(B/|s|)[\log\log(B/|s|)]^p\big\}^{-1},
\]
and extend it smoothly, nonnegatively and evenly to the punctured circle, taking \(B\) large. This profile is integrable precisely for \(p>1\). Its classical outer function is
\[
 f_W(z)=\exp\left[-\frac1{2\pi}\int_{-\pi}^{\pi}
        \frac{e^{iu}+z}{e^{iu}-z}W(u)\,du\right].
\]
The real part in the exponent before the minus sign is the Poisson extension of \(W\). Thus \(|f_W|\le1\), its boundary modulus away from zero is \(e^{-W}\), and evenness gives real coefficients. For smooth flat extension at zero we also need control of the conjugate phase. At \(s\ne0\) localize \(W\) by a smooth cutoff supported in \(|u-s|<|s|/2\), equal to one for \(|u-s|<|s|/4\), with \(k\)-th derivatives \(O_k(|s|^{-k})\). For the complementary part the conjugate kernel and any fixed number of its derivatives at \(s\) are bounded by powers of \(|s|^{-1}\) times \(\|W\|_1\). On the localized part transfer derivatives to the smooth cutoff times \(W\) and subtract its differentiated value at \(s\) in the principal value integral. The mean-value estimate cancels the simple cotangent pole. The cutoff derivatives and all local derivatives of the explicit profile grow at most polynomially in \(1/|s|\). Thus every fixed derivative of the conjugate phase has at most polynomial growth. Since \(W(s)/\log(1/|s|)\to\infty\), the chain rule implies a smooth flat boundary value and, for \(k\le2\), the same estimate \(|G^{(k)}|\le C_\eta e^{-(1-\eta)W}\) used in \eqref{eq:deriv}. The bounded outer function therefore supplies the code \eqref{eq:split}.

Now scale \(s=y t^{1/3}L_t^{-1/3}(\log L_t)^{-p/3}\). On compact positive \(y\)-intervals both terms in \(s^2/(4t)+2W(s)\) are of order \(S_{2p/3}(t)\), with positive limiting profiles proportional to \(y^2\) and \(1/y\). Monotonicity of the model near zero controls \(y<\delta\); the Gaussian tail controls \(y>D\), as before. Applying \eqref{eq:heat}, \eqref{eq:deriv} and Lemmas~\ref{l:witness}--\ref{l:polar} gives \(Q_C=\Theta(S_{2p/3})\). This proves the iterated-log existence assertion. It does not give a sufficient test for irregular error curves satisfying \eqref{eq:budget}.

\subsection{The mean and the tail are different resources}\label{s:energy}
In the first-log example multiply \(f\) by \((1-z)^2\). This inserts only a power at the saddle, so the two bounds in \eqref{eq:two} still apply. Write \(h_\lambda=w^2e^{-\lambda H}\), \(H=H_a(w)\). The second \(z\)-derivative equals its second \(w\)-derivative,
\[
 h_\lambda''= e^{-\lambda H}
   \{2-4\lambda wH'-\lambda w^2H''+\lambda^2 w^2(H')^2\}.
\]
The explicit logarithmic formula gives \(|wH'|+|w^2H''|\le C|H|\) and on the boundary \(|H|\le C\ell_s\Re H\) near zero by \eqref{eq:boundary}. Therefore \(|h_\lambda''|\le C(1+\ell_s^2)\) uniformly for \(0<\lambda\le1\). This bound is square integrable. As \(\lambda\downarrow0\), \(h_\lambda''\to2\) in boundary \(L^2\) by dominated convergence. Parseval controls the \(\ell^2\)-norm of \(n(n-1)(h_{\lambda,n}-h_{0,n})\); Cauchy--Schwarz with \(\sum_{n\ge2}(n-1)^{-2}<\infty\) gives convergence in \(\sum(1+n)|h_{\lambda,n}-h_{0,n}|\) (the first two coefficients converge directly). For \(h_0=(1-z)^2\), the positive mass and its first moment are both two. Thus \eqref{eq:split} has common photon mean tending to one. Conversely choose a unit code vector orthogonal to vacuum. Its mean is at least one and equality forces that vector to be \(\ket1\) up to phase. Scalar \(N\) and \(N^2\) compressions would then force every code vector to have zero expectation of \((N-1)^2\), impossible in dimension two. The infimum in the all-polynomial class is one and is not attained. The limiting codewords are \((\ket0+\ket2)/\sqrt2\) and \(\ket1\), whose second moments are two and one. Convergence of the means therefore does not preserve all the polynomial identities. Neither the rate constant nor its onset is uniform as \(\lambda\downarrow0\).

The classical square-root moment threshold \cite{stoyanov} gives a stronger restriction with a stronger resource. If a rank-\(K\ge2\) code has finite expectation of \(e^{c\sqrt N}\) on its unit vectors for a common \(c>0\), it cannot satisfy \eqref{eq:mom} with \(I_K\) in place of \(I_2\) at all orders. To prove this let \(M_n=V^*\ket n\bra nV\) and \(T_n=M_n-(\Tr M_n/K)I\). The sum \(\sum e^{c\sqrt n}\|T_n\|\) is finite by the trace bound in a finite basis. The strip-analytic function \(\sum T_n\cos(z\sqrt n)\) would have every derivative zero at zero by \eqref{eq:mom}. Fourier uniqueness on the symmetrized discrete measure would then force each \(T_n=0\), contradicting \(\operatorname{rank} M_n\le1\) and \(\sum M_n=I\). In particular a qubit with this tail has a first nonscalar moment of some finite order \(k\); diagonalize it to obtain \(G(s)=c' s^k+o(s^k)\), \(c'\ne0\). Lemma~\ref{l:witness} on \(\sqrt t\le s\le2\sqrt t\) gives a polynomial error floor. In fact on the class of qubits in all number-power domains, flat Gaussian optimal error and \eqref{eq:mom} are equivalent. A first nonscalar moment gives just this lower bound without the exponential tail condition. Conversely \eqref{eq:mom} gives a common polynomial decoder by the scalar Gram construction, even without disjoint number supports: the mixed logical matrix elements of every polynomial pair product vanish in any orthonormal logical basis. Equation~\eqref{eq:taylor} then gives flat error. Failure of the square-root tail bound alone does not guarantee a flat code.

For comparison, consider the elementary family
\begin{equation}\label{eq:sub}
 f_\delta(z)=\exp[-\lambda(1-z)^{-\delta}],\qquad 0<\delta<1 .
\end{equation}
It is flat because \(\Re(1-e^{-is})^{-\delta}\ge\cos(\pi\delta/2)|1-e^{-is}|^{-\delta}\). Section~\ref{s:kicks} proves the coefficient estimate \(|c_n|\le Ce^{-d n^{\delta/(1+\delta)}}\), valid also after multiplication by \((1-z)^2\). Thus for every \(\xi<1/2\), \(\xi>0\), some all-order code has finite \(e^{bN^\xi}\)-moment for every fixed \(b>0\). The low-mean argument applies to \((1-z)^2 f_\delta\) with \(|H|/\Re H\) bounded. The elementary family realizes every pure power \(Q_C(t)=\Theta(t^{-r})\), \(0<r<1/3\), with \(r=\delta/(\delta+2)\). Indeed the fixed-decoder upper error estimate is proved in Section~\ref{s:kicks}, and the converse follows from \eqref{eq:heat} with cost \(s^2/(4t)+b|s|^{-\delta}\), \(b=2\lambda\cos(\pi\delta/2)\).

For the unmodified function in \eqref{eq:sub}, more precisely, the \emph{witness} satisfies
\[
 I_G(t)\sim\frac{2}{A_f^2\sqrt{\delta+2}}\exp(-C t^{-r}),
 \quad C=\frac{\delta+2}{2} b^{2/(\delta+2)}(2\delta)^{-\delta/(\delta+2)} .
\]
For the model exponent \(s^2/(4t)+b|s|^{-\delta}\), substituting \(s=(2\delta bt)^{1/(\delta+2)}y\) gives two nondegenerate stationary minima at \(y=\pm1\), each of curvature \((\delta+2)/(2t)\) in \(s\). The boundary exponent differs from \(b|s|^{-\delta}\) by \(O(|s|^{1-\delta})=o(1)\) uniformly on fixed scaled neighborhoods of the minima. On their complement the rescaled model cost is separated above its minimum, using the divergence at zero and the Gaussian tail; outside a fixed small physical neighborhood boundedness of \(G\) gives exponential cost in \(1/t\). Gaussian integration at the two minima gives the prefactor. This stronger witness asymptotic does not give an optimal-error prefactor. The analogous first-log calculation \eqref{eq:lap} is only logarithmic.

\section{Fixed finite Gaussian blocks}\label{s:block}
The proof of \eqref{eq:budget} uses one-sided spectral support, not integrality of eigenvalues. For a self-adjoint generator \(H\ge0\), if every compression of a spectral projection is scalar then \(V^*e^{-isH}V\) is scalar for every \(s\). The KL products for all phase errors obey the same condition. The common Gram construction gives exact correction for any phase law. Otherwise choose logical \(u,v\) distinguishing a spectral projection. Their signed spectral-measure difference has nonzero Fourier transform \(G(s)\) by uniqueness. It is bounded analytic in the lower half-plane and continuous on its boundary. Mapping the disk conformally to the half-plane with center at an interior point where the transform is nonzero gives the Jensen bound used before, now with harmonic measure having density bounded below on compact boundary intervals. Hence \([-\log|G|^2]_+\) is locally integrable. The Gaussian kernel and proof of the endpoint exclusions go through without a discrete number basis.

In a fixed block of \(d<\infty\) oscillators with Gaussian covariance \(t\Sigma\), \(\Sigma>0\), select a positive rationally independent vector \(a\) and \(0<\kappa\le (a^T\Sigma^{-1}a)^{-1}\). Then
\[
 H_a=\sum_j a_jN_j,\quad
 \Sigma-\kappa aa^T\succeq0,\qquad
 \Phi_t^\Sigma=\Phi_t^{\Sigma-\kappa aa^T}\circ\Phi_{\kappa t}^{H_a}.
\]
The number eigenvalues of \(H_a\) are simple, so exact spectral compression is impossible on a qubit. A subsequent noise channel cannot reduce the optimal error since it can be included in the decoder. Thus \(\e_C(\Phi_t^\Sigma)\ge\e_C(\Phi_{\kappa t}^{H_a})\) and the Gaussian exclusions persist. For existence, place a one-mode code in mode one and the vacuum in every other mode. Its dephasing variance is exactly \(\Sigma_{11}t\). This realizes the matching rates with the same total mean photon number. Constants and onset may depend on the block, code and covariance. For singular covariance there is no such blanket converse: \(N_1+N_2\) is scalar on \(\operatorname{span}\{\ket{10},\ket{01}\}\). A number of modes increasing as \(t\) decreases is outside the result.

\section{Jump support and a polynomial obstruction}\label{s:levy}
Let \(\mu_t\) be the weakly continuous convolution semigroup of a phase process on \(\T=\mathbb R/(2\pi\mathbb Z)\), with Brownian variance coefficient \(\kappa\ge0\), known drift and jump measure \(\nu\) off zero. Thus \(\int(1\wedge\operatorname{dist}(x,0)^2)\,\nu(dx)<\infty\). Known deterministic drift can always be removed. The support in Theorem~\ref{t:jumps} is that of \(\nu\), not the support of the full law \(\mu_t\): with pure diffusion the latter is the whole circle even though there are no jumps.

\subsection{The first uncorrectable mixture of counts}
For a normal channel \(J\) on the trace class of a separable physical Hilbert space, write
\[
 \Theta_t=\sum_{j\ge0}p_j(t)J^j,\qquad
 p_j(t)=e^{-\eta t}(\eta t)^j/j!,\quad \eta>0,\qquad
 T_L=\frac1{L+1}\sum_{j=0}^L J^j .
\]
Exact correction means the full encoded channel has a CPTP left inverse on the logical space. For \(K=\dim C<\infty\), define Bell infidelity using the normalized state \(K^{-1/2}\sum_{j=1}^K\ket j\otimes\ket j\). Zero infimum Bell infidelity is equivalent to exact correction here even if a putative optimizer is not known to exist. To see this, if the complement restricted to the code is not a constant channel, some bounded Hermitian environmental observable has nonscalar logical compression. Its logical eigenvectors \(u,v\) have distinct conditional environment states. Measuring the reference as in Lemma~\ref{l:witness}, now with \(K\) equiprobable outcomes, bounds \(\|\sigma_u-\sigma_v\|_1\le 2K\sqrt e\). This gives strictly positive optimized error. Conversely constancy of the complement means every pair of Kraus operators has scalar compressed product on the code (use environmental matrix units). The KL isometry with the common Gram matrix supplies exact correction \cite{bkk}. This equivalence is used below only on a fixed finite-dimensional logical input.

\begin{lemma}\label{l:poisson}
Let \(d\) be the first \(L\ge1\) for which \(T_L\) is not exactly correctable on that code. If \(d<\infty\), then \(\e_C(\Theta_t)=\Theta(t^d)\). If there is no such \(d\), one decoder exactly corrects \(\Theta_t\) for all \(t\).
\end{lemma}
\begin{proof}
If a channel contains \(T\) as a convex component of weight \(p\), its optimized error is at least \(p\e_C(T)\), since for each fixed recovery Bell infidelity is nonnegative and affine in the physical channel. At sufficiently small time \(p_j(t)\ge p_d(t)\) for \(0\le j\le d\), hence \(\Theta_t\) contains \(T_d\) with weight \((d+1)p_d(t)\). Thus \(\e_C(\Theta_t)\ge(d+1)p_d(t)\e_C(T_d)\), where the last factor is a strictly positive constant independent of \(t\). A decoder exact for \(T_{d-1}\) is exact for each of its positively weighted terms, since their nonnegative Bell infidelities average to zero. The remaining Poisson tail is \(O(t^d)\). For infinite \(d\), use the channel \(S=\sum_{j\ge0}2^{-j-1}J^j\), with countable weighted Kraus representation. Every pair of its Kraus operators occurs up to nonzero factors in some finite \(T_L\), so obeys KL. Their common Gram isometry gives an exact decoder for \(S\), necessarily exact for every positively weighted \(J^j\).
\end{proof}
For finitely many atomic unitary jumps, the first failure is the minimum of the \emph{maximum} of two word lengths with nonscalar relative compression, not of their sum. For a one-sided angle \(\alpha\), if \(r\) is the first positive index with nonscalar \(V^*U_{r\alpha}V\), this gives \(d=r\). For positive rates at both \(\alpha,-\alpha\), words of length at most \(L\) realize all net indices between \(-L\) and \(L\); their differences cover \([-2L,2L]\). Thus \(d=\lceil r/2\rceil\). The lemma is a specialization of the graded-error viewpoint, not an integer law for arbitrary mixtures of diffusion and jumps.

\begin{proof}[Proof of Theorem~\ref{t:jumps}]
For a fixed code choose the continuous nonzero \(G\) in Section~\ref{s:env}. If \(H_\nu\) is infinite it equals the circle. Finite signed words in nonidentity support points are dense, so some
\(z=x_1+\cdots+x_k-y_1-\cdots-y_l\) satisfies \(|G(z)|>0\). Zero-length positive or negative words are allowed, but \(G(0)=0\) excludes \(k=l=0\). Choose neighborhoods about the individual letters bounded away from zero on whose product the absolute value remains bounded below. Their union \(A\) has finite positive mass \(\eta=\nu(A)\) and every chosen neighborhood has positive mass. The L\'evy--Khintchine formula splits off a compound-Poisson process of intensity \(\eta\) and jump law \(\rho=\nu|_A/\eta\): subtract its finite jump exponent from the full one, adjusting the drift by the finite compensation integral. The residual exponent still has the same Brownian part and positive jump measure \(\nu-\nu|_A\). Since phase rotations commute, the full channel is the Poisson channel for \(J=\Phi_\rho\) followed by this residual channel. This step does not condition on no jumps of the full process, an event that may have probability zero.

The law of \(T_L\), for \(L=\max(k,l)\), contains both \(\rho^{*k}\) and \(\rho^{*l}\) with positive weights, using \(\rho^{*0}\) as the point mass at zero. If \(k=l\) the same component is used in both independent draws. Independent draws from these laws hit the two chosen words' neighborhoods with positive probability. The integral in Lemma~\ref{l:witness} is thus strictly positive. Some \(d\le L\) exists in Lemma~\ref{l:poisson}, which gives the polynomial floor for the extracted channel and hence, by degradation, for the original channel. The argument does not assert that the extracted exponent is optimal for the full process.

If \(H_\nu\) is finite it lies in the \(q\)-th roots of unity for some \(q\ge1\). On the isometric copy \(W_q\ket n=\ket{qn}\) all these jumps act identically. (In this case all nonzero jump support is bounded away from zero.) After known drift cancellation the channel on the copy is exactly ordinary Brownian number dephasing at time \(\kappa q^2t\). Any decoder on the copy transfers to its preimage, and any decoder on the preimage extends by arbitrary preparation on the unused complement. Thus for the embedded code the optimized error equals that of the unembedded Brownian code at this rescaled time. If \(\kappa=0\) the sector is noiseless. Otherwise Section~\ref{s:construction} supplies a fixed flat code, even with the stated Gaussian logarithmic orders when parameter-dependent decoding is allowed. The embedding multiplies the mean by \(q\).
\end{proof}

\paragraph{When the floor is linear.}
If \(\nu\) has a nonzero absolutely continuous component, the boundary-log argument of Section~\ref{s:budget} gives \(|G|>0\) almost everywhere for every code. Select a finite positive restriction on an annulus away from zero where \(\int|G|^2\,d\nu>0\). For the extracted compound-Poisson law, the no-jump and single-jump terms of Lemma~\ref{l:witness} give \(p_0p_1\int|G|^2\,d\rho/8\), of order \(t\). This works even when the rest of the process has infinite activity. For finite-rate absolutely continuous kicks added to diffusion and a flat Brownian code the matching \(O(t)\) follows by using its Brownian decoder on the no-jump event and upper bounding the other branch's infidelity by one, without providing the count to the decoder. For example, infinite-activity wrapped symmetric stable noise with exponent \(0<\zeta<2\) also has a linear floor. On an all-moment code a matching upper bound follows by decoding the encoding subspace unchanged and preparing on its complement: the Bell overlap is at least \(\sum_{n,k}p_np_k e^{-ct|n-k|^\zeta}\) with \(p_n=\Tr(V^*\ket n\bra nV)/2\), whose deficit is \(O(t)\) by \(1-e^{-x}\le x\). For the particular first-log code (with or without the quadratic prefactor) its witness is nonzero at \emph{every} nonidentity angle, and the same thinned linear lower bound holds for any nonzero jump measure, not just absolutely continuous ones.

The single-mode hypothesis in the jump criterion has content distinct from Section~\ref{s:block}. For a subgroup \(H\subseteq\T^d\) and a nonzero \(q\in\N_0^d\) with \(q\cdot x=0\bmod 2\pi\) on \(H\), the ray \(\ket n\mapsto\ket{nq}\) removes all these jumps and leaves only scalar phase diffusion of variance \(t q^T\Sigma q\) and known drift. Thus even the infinite subgroup of opposite rotations in two modes permits flat codes on the diagonal ray. No necessity theorem for multimode jumps or general singular covariances follows.

\section{Irrational Poisson kicks of prescribed finite order}\label{s:kicks}
Fix \(\alpha/(2\pi)\) irrational, \(m\ge1\), a shape parameter \(0<\delta<1\) and \(\lambda>0\). Use the function
\begin{equation}\label{eq:product}
 f_m(z)=\exp\left[-\lambda\sum_{k=-(m-1)}^{m-1}(1-e^{ik\alpha}z)^{-\delta}\right].
\end{equation}
The shape parameter is distinct from the logarithmic threshold parameter of Theorem~\ref{t:gauss}. Each summand has positive real part in the disk; conjugate pairing makes the Taylor coefficients real. At boundary angle \(k\alpha\), \(|k|<m\), exactly one factor in this product of exponentials is flat. The other factors are analytic and nonzero there. At every other angle the product is nonzero. Consequently the coefficients decrease rapidly, \(f_m(0)>0\), and
\begin{equation}\label{eq:cross}
 \sum_n c_n n^h e^{-ik\alpha n}=0,\qquad h\ge0,\quad |k|<m .
\end{equation}
The sums converge absolutely. Apply \eqref{eq:split}, obtaining a code \(C_m\) in every number-power domain with \(G(s)=f_m(e^{-is})/A_f\).

\begin{theorem}\label{t:order}
Under independent Brownian rotation of variance \(\kappa t\), \(\kappa\ge0\), and one-sided Poisson kicks of angle \(\alpha\) at rate \(\eta>0\), the code \(C_m\) satisfies \(\e_{C_m}(t)=\Theta(t^m)\). One fixed recovery attains the upper order.
\end{theorem}
\begin{proof}
Use the linear span of the errors \(U_{j\alpha}p(N)\), \(0\le j<m\), for all complex polynomials \(p\). Products of an adjoint error and an error restrict to polynomials times \(U_{k\alpha}\) with \(|k|<m\). Their diagonal compressions agree by \eqref{eq:cross}, and disjoint supports kill off-diagonal compressions. The Gram construction in Section~\ref{s:construction} therefore gives a \emph{common} decoder for this entire mixed span. Independently correcting two sets of errors would not establish this. Conditional on \(j<m\) jumps the residual diffusion rotation has the approximation \eqref{eq:taylor} after multiplication by \(U_{j\alpha}\), and its correction error is \(O(t^M)\) for every prescribed \(M\) by choosing the analysis degree sufficiently high. The decoder itself does not use \(j\), \(t\) or the degree. Counts \(j\ge m\) have total probability \(O(t^m)\). For the converse discard the diffusion by degradation and use the two ordered zero- versus \(m\)-count terms in the environmental kernel:
\[
 \e_{C_m}(t)\ge p_0(t)p_m(t)|G(m\alpha)|^2/8 .
\]
Irrationality ensures that \(m\alpha\) is not one of the selected centers, so the right-hand side is bounded below by a positive multiple of \(t^m\).
\end{proof}
In particular, even for this one fixed noise law there is no finite power floor uniform in the choice of code. This does not evade the obstruction to a \emph{single} flat code. The same construction zeros finitely many prescribed differences for more than one atomic angle when the center set is symmetrized. Exact order then requires checking the first omitted differences rather than simply counting factors.

As a check of jump orders in a setting with an exactly computable finite cross block, use the distinct polynomial
\[
 (1-z)\prod_{k=1}^{m-1}(1-2\cos(k\alpha)z+z^2),\qquad
 \alpha=2\pi(\sqrt5-1)/2 .
\]
The signed coefficients give a finite surrogate code for jump-only noise. It has the designated zeros but not the infinitely flat centers of \eqref{eq:product}. For one-sided jumps at unit rate, the \((n,k)\) entry of \(X\) is \(\sqrt{p_0(n)p_1(k)}\exp[t(e^{-i\alpha(n-k)}-1)]\), with \(p_j(n)\) the logical number probabilities. For symmetric kicks replace the inner phase by its cosine. In Figure~\ref{fig:jumps} the slopes for the last decade are within \(0.01\) of \(1,2,3,4,5\) for the one-sided examples and \(1,1,2,2,3\) for the symmetric ones. This checks the distinction between maximum and total word length. It does not numerically test the infinite-dimensional mixed decoder.

\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/jump-orders.pdf}
\caption{Jump-only noise on finite polynomial codes. Left: the Bell infidelity
\((1-\|X\|_1)/2\) for \(m=4\), computed from the cross block for kicks
of \(+\alpha\) only (circles) or equiprobable \(\pm\alpha\) (squares).
Right: for each \(m\) the slope is
\(\log_{10}[\e(10^{-4})/\e(10^{-5})]\); the horizontal offsets separate
the two markers. Neither panel includes Brownian diffusion.}
\label{fig:jumps}
\end{figure}

\Needspace{8\baselineskip}
\begin{lemma}[Fixed-decoder residual-angle estimate]\label{l:gevrey}
For the fixed mixed-error decoder of Theorem~\ref{t:order}, the corrected Bell infidelity conditional on a rotation \(U_{j\alpha+x}\), \(0\le j<m\), is at most \(C\exp(-c|x|^{-\delta})\) for small \(|x|\). Averaged over a centered Gaussian of variance \(v\) it is at most \(C'\exp[-c'v^{-r}]\), \(r=\delta/(\delta+2)\), for small \(v>0\).
\end{lemma}
\begin{proof}
For the one-center factor, take a complex disk in the boundary variable of radius \(\eta_0|s|\) about \(s\ne0\) small. With \(\eta_0\) sufficiently small, the argument of \(1-e^{-iz}\) on this disk remains in a slightly larger sector about the positive real axis than the right half-plane, chosen so \(\delta|\arg(1-e^{-iz})|<\pi/2\) uniformly. Its modulus is comparable to \(|s|\). Cauchy's estimate bounds the \(k\)-th boundary derivative by
\(k!(C/|s|)^k e^{-d|s|^{-\delta}}\). Maximizing in \(|s|\) gives \(C^{k+1}(k!)^{1+1/\delta}\), with ordinary analytic derivative bounds on the compact complement. Integrating by parts \(k\) times and minimizing \(C^{k+1}(k!)^{1+1/\delta}/n^k\) (take \(k\) of order \(n^{\delta/(1+\delta)}\) with a small coefficient) gives the one-center bound \(|c_n|\le Ce^{-d' n^h}\), \(h=\delta/(1+\delta)\). Rotation does not change coefficient moduli. In a fixed product, \(\sum_i n_i^h\ge(\sum_i n_i)^h\) and the number of compositions of \(n\) into a fixed number of parts grows polynomially. Reducing \(d'\) absorbs this polynomial and gives the same tail estimate for \eqref{eq:product}.

The square of \(\|N^M V\|\) is bounded by \(C\sum_n n^{2M}e^{-d'n^h}\). For example split off half the tail and maximize \(n^{2M}e^{-d'n^h/2}\); taking the square root gives \(C K^M (M!)^{1/h}\) by Stirling's inequality. Hence
\[
 \|N^M V\|/M!\le C K^M(M!)^{1/\delta}.
\]
In \eqref{eq:taylor} take \(M\) to be a small fixed multiple of \(|x|^{-\delta}\), rounded to an integer. This gives remainder \(C e^{-c|x|^{-\delta}}\) and the same bound for infidelity by the polynomial comparison above. For a Gaussian draw split at \(|x|=v^{1/(\delta+2)}\): inside use the angle bound, outside use the Gaussian tail and infidelity at most one. Both cost \(C'e^{-c' v^{-r}}\).
\end{proof}

\section{Angular uncertainty and the cost of a nonzero kick}\label{s:jitter}
Suppose each Poisson event independently adds \(\alpha+\sigma Z\), \(Z\sim\mathcal N(0,1)\). The Brownian variance is still \(\kappa t\). Hold \(m\ge2\), the nominal angle, rate, and the code \eqref{eq:product} fixed. Write \(\e_m(t,\sigma)\) for its optimized error. Varying \(\sigma\) with \(t\) compares different noise models, not one L\'evy process with a fluctuating parameter.

\par\medskip\noindent\begin{minipage}{\linewidth}
Figure~\ref{fig:jitter} shows a finite-window calculation at the one-kick saddle. It illustrates the lower-bound argument, not the crossover between error orders.

\captionsetup{type=figure}\centering\includegraphics[width=.90\linewidth]{figures/local-jitter.pdf}
\caption{A one-event jitter diagnostic for \(m=3\), \(\delta=1/2\), \(\lambda=0.8\)
and \(\alpha=2\pi(\sqrt5-1)/2\). At each width, integrate
\(|f_m(e^{-i(\alpha+x)})|^2\) against the Gaussian of variance \(\sigma^2\)
over \(0.05x_*\le |x|\le3x_*\), calling the result \(J_{\rm loc}\). Here \(b=2\lambda\cos(\pi\delta/2)\) and \(x_*=(b\delta\sigma^2)^{1/(\delta+2)}\). The
ordinate is \((-\log J_{\rm loc})/S_*-1\), with \(S_* = x_*^2/(2\sigma^2)+b x_*^{-\delta}\).
This diagnostic omits both the tails and the code normalization. Its excess cost
is not a recovery error. The segments join the four quadrature values.}
\label{fig:jitter}
\end{minipage}\par\medskip

\begin{theorem}\label{t:jitter}
Let \(r=\delta/(\delta+2)\). Uniformly at sufficiently small positive \(t,\sigma\), for positive constants depending on the fixed parameters,
\begin{align}
 c_1\max\{t^m,\;t e^{-C_1\sigma^{-2r}}\}
 &\le \e_m(t,\sigma) \notag\\[-2pt]
 &\le C_2\{t^m+e^{-c_2t^{-r}}+t e^{-c_2\sigma^{-2r}}\}.\label{eq:jitter}
\end{align}
The upper bound uses the fixed decoder in Theorem~\ref{t:order}.
\end{theorem}
\begin{proof}
Conditional on \(j<m\) counts the residual Gaussian variance is \(v_j=\kappa t+j\sigma^2\le\max(\kappa,m-1)(t+\sigma^2)\). Lemma~\ref{l:gevrey} bounds the zero-count contribution by \(C e^{-ct^{-r}}\) (zero if \(\kappa=0\)). The terms with \(1\le j<m\) have total weight \(O(t)\) and error at most \(C e^{-c(t+\sigma^2)^{-r}}\). The inequality \((t+\sigma^2)^{-r}\ge2^{-r}\min(t^{-r},\sigma^{-2r})\) separates the two exponentials. The uncorrected Poisson tail contributes \(O(t^m)\).

For the lower bound drop the Brownian noise. The ordered count-pair contributions from \((0,1)\), \((1,0)\) give
\[
 \e_m(t,\sigma)\ge \frac{p_0p_1}{8}\mathbb E|G(\alpha+\sigma Z)|^2 .
\]
Near \(\alpha\) only one factor vanishes and
\(-\log|G(\alpha+x)|^2=b|x|^{-\delta}+O(1)\), \(b=2\lambda\cos(\pi\delta/2)>0\). The remainder in the single singular term is \(O(|x|^{1-\delta})\) and the other factors are regular and nonzero. Balance \(x^2/(2\sigma^2)+b|x|^{-\delta}\) at \(x_*=(b\delta\sigma^2)^{1/(\delta+2)}\). Integrating over \([x_*,2x_*]\) gives at least \(c\exp[-C\sigma^{-2r}]\), absorbing the polynomial Gaussian normalization and interval width. More precisely, scaling \(x=\sigma^{2/(\delta+2)}y\) gives the local rate \(y^2/2+b|y|^{-\delta}\). Its minimum is \((\delta+2)(b\delta)^{2/(\delta+2)}/(2\delta)\). Boundedness of \(G\) controls the complement of the fixed local neighborhood at cost exponential in \(-1/\sigma^2\). The small and large scaled-\(y\) regions have costs exceeding the minimum, so this constant is the leading one in \(-\sigma^{2r}\log\mathbb E|G(\alpha+\sigma Z)|^2\), not in the optimized error.

The zero- versus \(m\)-count contribution gives \(p_0p_m\,\mathbb E|G(m\alpha+\sqrt m\,\sigma Z)|^2/8\). The expectation tends to \(|G(m\alpha)|^2>0\) and is bounded away from zero uniformly for small \(\sigma\). The two comparisons prove the lower inequality.
\end{proof}

It follows that \(\sigma(t)^{-2r}/L_t\to\infty\) preserves \(\Theta(t^m)\), whereas \(\sigma(t)^{-2r}/L_t\to0\), \(\sigma(t)\to0\), gives \(\log\e_m/\log t\to1\). At any fixed positive \(\sigma\), a continuously distributed kick gives the linear order \(\Theta(t)\) by Section~\ref{s:levy}. The scale separating the two small-width regimes is \(L_t^{-(\delta+2)/(2\delta)}\). Constants on the two sides of \eqref{eq:jitter} need not match. There is no sharp transition constant or established interpolating exponent when \(\sigma^{-2r}\asymp L_t\). The constants are for fixed \(m,\alpha,\delta,\lambda,\eta,\kappa\), not uniform as flat centers approach each other. A shared offset would have count-conditioned kick variance \(j^2\sigma^2\), rather than \(j\sigma^2\).

\Needspace{8\baselineskip}
\begin{proposition}\label{p:energy}
Suppose \(V^*NV=E I\) as a quadratic-form compression on \(\Dom N^{1/2}\), and \(V^*U_\theta V=aI\), \(0<|\theta|\le\pi\). Write \(w=4\sin^2(\theta/2)\), \(B_\theta=\min(4,2|\theta|)\). Then
\[
 E\ge1+\frac{w}{2(B_\theta+w)} .
\]
\end{proposition}
\begin{proof}
Choose \(u\) in the code orthogonal to vacuum and \(v\) orthogonal to \(u\) in the code, both unit vectors. Write \(\Delta=E-1=\sum_{n\ge2}(n-1)|u_n|^2\ge0\). Then \(|u_1|^2\ge1-\Delta\) and \(|v_1|^2\le\Delta\) by Bessel's inequality. Since \(E\ge2-2|v_0|^2-|v_1|^2\), we have \(|v_0|^2\ge(1-2\Delta)/2\). The positive bounded operator \(W=2-2\cos[\theta(N-1)]\) has scalar compression, being a linear combination of \(I,U_\theta,U_\theta^*\). It vanishes at \(n=1\) and equals \(w\) at zero. For integer \(k\ge1\), \(4\sin^2(k\theta/2)\le kB_\theta\) by \(\sin^2 y\le\min(1,|y|)\). Thus
\[
 B_\theta\Delta\ge\bra u W\ket u=\bra v W\ket v\ge w(1-2\Delta)/2 .
\]
Rearrangement proves the claim.
\end{proof}
This nonsharp gap excludes the near-one mean construction for correctable nonzero kick angles together with scalar number compression. For \(C_m\), \(m\ge2\), the bound at the principal representative of \(\alpha\) is already uniform in \(m\) for fixed \(\alpha\). In fact one may take the largest of the bounds for the differences \(k\alpha\), \(1\le k<m\). This gives a lower bound, not a minimum-energy formula or a uniform upper bound on the energy of the construction.

\section{Finite moment checks and displacement noise}
For \(\delta=1/2,\lambda=1\) in the one-center family, coefficient summation through \(n=100\,000\) gives \(A_f\approx0.42647147\) and common mean approximately \(4.74859\). The binary environment trace distance is \(|f(e^{-i\theta})|/(2A_f)\), approximately \(0.118519\) at \(\theta=0.1\), \(9.78\times10^{-4}\) at \(0.01\), and \(2.27\times10^{-10}\) at \(0.001\). For \((1-z)^2 f_\delta\), taking \(\lambda=0.1,\ 0.05\) gives means \(1.03092,\ 1.01554\) at cutoff \(300\,000\). These are finite estimates and increasingly long tails matter as \(\lambda\) decreases. For instance the signed fourth moment of the unmodified \(\lambda=1\) example truncated at \(n=100\,000\) is about \(1.07\), although the infinite signed sum is zero. The proof of flatness is not a numerical cancellation test.

The main results concern rotations generated by \(N\), not amplitude damping or Weyl displacements. For comparison, consider a smooth compact-syndrome construction \cite{shaw,matsuura}. Choose a smooth unit bump \(h\) supported in \((-w,w)\), \(2w<D\), and normalized Fourier coefficients \(b_n\), \(n\in\mathbb Z\), of a smooth periodic bump supported in \((-a,a)\), \(a<\pi/2\). The states \(\sqrt2\sum_{n\ {\rm even}} b_n h(x-nD)\) and \(\sqrt2\sum_{n\ {\rm odd}} b_n h(x-nD)\) are Schwartz. Their sublattice weights have equal moments since \(\sum |b_n|^2e^{ins}\), the bump autocorrelation, vanishes near \(\pi\). Differential monomials have zero off-diagonal compressions by separated supports, and identical diagonal entries by expansion about \(nD\) and equality of the moments. For a displacement by \((q,p)\), \(|q|<D-2w\) leaves only equal-index overlaps and the diagonal difference is a common bump integral times \(\sum(-1)^n|b_n|^2e^{inpD}\). It vanishes for \(|p|<(\pi-2a)/D\). Pairwise differences give exact correction of the half-sized rectangle. 

No analogous interval of binary number rotations is exactly correctable on a normalizable one-mode qubit: the nonzero witness \(G\) would vanish on an arc. The Gaussian constructions have infinite number support and imply no finite implementation cost. We do not consider growing encodings, active control or postselection. The sharp constant in \eqref{eq:two}, a fixed decoder at that scale and the comparable-width jitter law remain open.

\Needspace{10\baselineskip}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI, including Codex, assisted with mathematical derivations, literature analysis, critique and numerical controls. Astra 6.2 assisted with figures and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}